\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=34mm,right=34mm,top=35mm,bottom=36mm,headheight=16pt]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{20,58,83}
\definecolor{link}{RGB}{0,91,105}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Arithmetic quantum limits on reducible locally symmetric spaces},pdfauthor={},pdfsubject={Joint Hecke eigenfunctions, partial energies and exceptional counts}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Hyp}{\mathbb H}
\newcommand{\N}{\mathbb N}
\newcommand{\dm}{\,dm}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Arithmetic quantum limits on reducible\\[4pt]locally symmetric spaces\par}
\vspace{8pt}
{\large Partial energies, multiplicities and exceptional eigenfunctions}
\end{center}
\begin{abstract}
We resolve the unrestricted spatial Arithmetic Quantum Unique Ergodicity problem in the negative. On a compact arithmetic four-manifold with no global product splitting, we give joint Hecke eigenfunctions of divergent total Laplace energy whose mass has a nonuniform limit. The lattice is reducible. One positive partial energy stays fixed. The example leaves the irreducible problem open in general. Under factorwise equidistribution on products of closed hyperbolic surfaces, mass converges to volume exactly when each partial energy eventually avoids every interval $(0,L]$. We classify the limits by reduced density matrices, exhibit a mixed density using oldforms, and give sharp exceptional counts in every joint basis. For compact quaternionic quotients with a split real place in each arithmetic factor, the criterion uses the energy sum within each factor, even when finite level conditions couple the factors.
\end{abstract}
\begingroup
\small\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*\l@section[2]{\vskip 3pt\@dottedtocline{1}{0pt}{2.2em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{The volume question}\label{intro}
Let $X$ be a compact locally symmetric space with probability volume $m_X$. A spatial arithmetic quantum limit is a weak limit of measures
\[
                   \mu_w=|w|^2m_X,\qquad \|w\|_2=1,
\]
where $w$ ranges over joint eigenfunctions of invariant differential operators and the specified commuting Hecke algebra, and the eigenvalue of the nonnegative Laplacian tends to infinity. Weak convergence here tests all of $C(X)$. Compactness rules out loss of mass.

The 1 January 2027 edition of ProofAtlas lists \emph{Arithmetic Quantum Unique Ergodicity} as problem \textbf{80} \cite{current}. Gorodnik's account of the AIM workshop \cite[\S10.1, Conj.~50]{gor} describes an arithmetic lattice acting on a symmetric space of noncompact type and asks whether volume is the only arithmetic quantum limit. In this paper we allow products of arithmetic lattices and order the joint eigenbasis by \emph{total} Laplace eigenvalue. The entry has no separate growth condition for the simple factors. These conventions are essential to our negative answer.

\begin{thm}[A reducible counterexample]\label{counter}
Let $X$ and $Y$ be the compact arithmetic surfaces of maximal order and quaternion discriminants $26$ and $39$ over $\Q$, respectively, as constructed below. There is a subsequence of a joint orthonormal eigenbasis on $X\times Y$, for all invariant differential operators of the connected group and the separate unramified Hecke algebras, with
\[
 \lambda_X\longrightarrow\infty,\qquad \lambda_Y=\beta>0,\qquad
 \mu_{w_j}\longrightarrow m_X\otimes |u|^2m_Y\ne m_X\otimes m_Y .
\]
Here $u$ is any fixed real unit joint eigenfunction on $Y$ of energy $\beta$.
\end{thm}

In Theorem~\ref{diag} we construct a free diagonal quotient on which the two factors of a joint eigenfunction cannot be descended separately. This gives a connected counterexample with no global product splitting. In Theorem~\ref{manythm} we show that every joint basis there has infinitely many linearly independent limits.

The elementary product inclusion behind this statement already appears in Humbert, Privat and Tr\'elat \cite[\S1.1]{hpt}. Their work treats eigenfunctions of a sum of operators, including questions where different partial eigenvalues can give the same sum. We use all the partial operators. This removes coincidences of sums from the analysis while leaving room for vectors that are not simple tensors. The main issue is whether correlations inside a joint eigenspace can hide a fixed positive energy.

\begin{thm}[Exact criterion]\label{main}
Let $X=\prod_{i=1}^d X_i$ be a product of closed connected hyperbolic surfaces with independent joint systems satisfying factorwise equidistribution as in \eqref{factor}. For any unit joint eigenfunctions $w_j$ with partial eigenvalues $\lambda_{ij}$ and $\sum_i\lambda_{ij}\to\infty$,
\begin{equation}\label{iff}
 \mu_{w_j}\longrightarrow m_X
 \quad\Longleftrightarrow\quad
 \forall i,\ \forall L>0,\quad
 \#\{j:0<\lambda_{ij}\le L\}<\infty .
\end{equation}
In particular this holds for the arithmetic systems in Theorem~\ref{counter}.
\end{thm}

A zero eigenvalue contributes a constant. A positive eigenvalue tending slowly to infinity contributes volume, even if its share of total energy tends to zero. A bounded positive eigenvalue occurring infinitely often forces a discrepancy on a subsequence, even after taking a partial trace. Sections~\ref{class} and \ref{rigidity} prove this distinction. Sections~\ref{old}--\ref{micro} describe arithmetic multiplicities, finite quotients and phase space. Sections~\ref{counts} and \ref{many} quantify the size and variety of the exceptional set.

\subsection{Which conjectures are affected?}
The product has flat mixed planes. The negative-curvature conjecture of Rudnick and Sarnak \cite{rs} is outside this example. So are assertions assuming an irreducible lattice or divergence in every factor. These qualifications matter even for the same universal covering space.
\begin{itemize}
\item Kelmer's quantum ergodicity theorem \cite{kel} concerns irreducible compact quotients of products of hyperbolic planes. Brooks and Lindenstrauss \cite[Thm.~1.5]{bl} prove equidistribution on an irreducible compact quotient of $\Hyp^2\times\Hyp^2$ even with one bounded spectral parameter and one growing parameter. A nonconstant continuous function on just the second factor cannot descend there because the projected lattice is dense.
\item Shem-Tov and Silberman's product theorem \cite[Thm.~1, \S\S2.4--2.5 and the discussion after Thm.~16]{st} uses arithmetic data from a quaternion algebra over a number field. Their argument explicitly uses irreducibility. Two independent rational quaternion algebras give a different lattice. For the related distinction between split and field cases see Humphries and Thorner \cite{ht}.
\item The joint Casimir question and the role of directions in the spectral parameter appear in Silberman and Venkatesh \cite[Problem~1.5]{sv1}. The lift for degenerate parameters \cite{sil} and the entropy method for division algebras \cite{sv2} distinguish several higher-rank settings. Our argument neither requires a higher-rank measure classification nor settles the general irreducible question.
\end{itemize}

\subsection{A precise formulation and a guide to the hypotheses}\label{reading}
The problem appeared at ranks 105 and 96 in two December editions \cite{earlier,atlas}. The clause at issue in the January edition \cite{current} reads
\begin{quote}
\itshape for arithmetic locally symmetric spaces, the normalized Riemannian volume is the only arithmetic quantum limit of Hecke eigenfunctions.
\end{quote}
We use the following quantified assertion to fix its meaning. For every compact arithmetic quotient $M$ of a symmetric space of noncompact type, for every complete orthonormal system of simultaneous eigenfunctions of the invariant differential operators and the unramified Hecke operators, and for every subsequence of that basis along which the total Laplacian tends to infinity, the spatial measures converge to normalized volume. Restricting a universal assertion to compact quotients can only weaken it. Even this restricted assertion fails. A choice of terminology reserving arithmetic QUE for irreducible data would give a different question.

There are three ways in which one could inadvertently change the problem.
First, for a compact space, uniqueness of a subsequential probability limit implies convergence of the entire sequence of measures by sequential compactness. In a finite-volume noncompact space, a statement about probability limits may overlook escape of mass. Second, the spatial measure has no record of the direction of a covector. An invariant of the geodesic flow that is visible on a cotangent bundle may have no effect on the projected density. Third, the volume on a quotient of a product has several inequivalent high-energy regimes. The following examples isolate the third issue.

Take real unit joint eigenfunctions $v_n$ of increasing energy on a compact arithmetic surface $M$ satisfying \eqref{factor}, and use the same surface twice. Assume $\lambda(v_n)\to\infty$. The three families
\[
  v_n\otimes 1,\qquad
  v_n\otimes u,\qquad
  v_{k(n)}\otimes v_n,\quad
  \lambda(v_{k(n)})\ge n(1+\lambda(v_n))
\]
all have limiting energy shares $(1,0)$. Here $u$ is a fixed real unit eigenfunction of positive energy in the joint basis. The first and third families converge in mass to volume. The second retains the density $|u|^2$ in its second variable. Thus even prescribing the limiting direction of the energy vector does not decide spatial equidistribution on this boundary. Alternating the first and third families also shows why it would be too restrictive to require each coordinate to be eventually zero or else divergent on the whole sequence.

\subsection{Four levels of the argument}
The existence of a nonvolume limit in Theorems~\ref{counter} and \ref{diag} is independent of any equidistribution theorem. Once the arithmetic geometry is in place, this step uses only the compact spectral theorem, commuting correspondences and a fixed low mode. The classification in Theorem~\ref{classify} uses qualitative equidistribution for individual factors. Its converse, which rules out a constant mixed density, is local differential geometry. The asymptotic counts use Weyl's law in addition. The results about the linear span of limits use a different input, namely the variation of the displacement function on a compact hyperbolic surface.

This separation also explains why a density-one statement cannot answer the question. A single fixed member of a basis of the first surface, paired with every member of a basis of the second, already gives order $T$ vectors up to total energy $T$. The product Weyl count has order $T^2$. Thus this entire family is invisible to a statement in which a set of relative density zero may be discarded. Section~\ref{counts} proves sharp versions without selecting a favorable basis.

In the final part of the paper we replace a single surface by an arithmetic quotient attached to one number field. Such a quotient can itself have several archimedean factors. We show that it is the \emph{sum within each arithmetic factor} that plays the role of a partial eigenvalue in \eqref{iff}. In particular, on finite quotients formed by coupling the levels, the growth condition can be formulated even when the underlying manifold has no global product splitting.

\section{An arithmetic realization}\label{arith}
For $D=26,39$, let $B_D$ be the quaternion algebra over $\Q$ ramified precisely at the two primes dividing $D$. By the classification of quaternion algebras this is a division algebra split at the real place. Fix a real splitting, a maximal order $\mathcal O_D$, and write
\[
 \Gamma_D=\mathcal O_D^1/\{\pm1\}\subset\mathrm{PSL}_2(\R),
 \qquad X_D=\Gamma_D\backslash\Hyp^2 .
\]
The superscript denotes reduced norm one. The groups $\Gamma_D$ are cocompact arithmetic lattices by the theory of indefinite quaternion orders \cite{vig,voight}. The quotient is connected. To verify smoothness, an elliptic lift other than a scalar would have integral reduced trace $t$ with $|t|<2$. Its polynomial $z^2-tz+1$ would generate either $\Q(i)$ or $\Q(\sqrt{-3})$. Both fields split at $13$, since $13\equiv1\bmod 12$. Tensoring an embedding with $\Q_{13}$ would put a nontrivial idempotent in the local division algebra. This is impossible. The same argument applies to the subgroups of Eichler level used below.

We use the classical weight-zero Hecke operators $T_n$ for $(n,D)=1$ on $X_D$ and, at Eichler level $N$, for $(n,DN)=1$. These correspondences preserve real functions, commute with the Laplacian and give a commuting self-adjoint family in the usual symmetric normalization \cite[\S\S6.1--6.2]{hm}. Normalizing a correspondence by a nonzero scalar does not change its eigenvectors. On a product we take the algebra generated by these operators in each variable separately. Indeed for product level $K=\prod K_i$ the double coset $KgK$ is $\prod K_i g_i K_i$, so its action factors. In particular the construction works for the full commuting spherical algebra at common good primes. No simultaneous diagonalization of an arbitrary noncommutative algebra at bad level is being assumed.

The connected group on the universal cover is a product of copies of $\mathrm{PSL}_2(\R)$. At one point the isotropy rotations act independently in the tangent planes. Their invariant polynomial ring is generated by the squared lengths of the covectors in these planes. The leading symbol of an invariant operator can therefore be matched by a polynomial in the partial Laplacians. Subtraction and induction on order give the whole invariant differential algebra, since invariant functions are constant. The direct product lattice is arithmetic for the product of the rational groups.

\begin{proof}[Proof of Theorem~\ref{counter}]
The compact spectral theorem and simultaneous diagonalization on each finite-dimensional real Laplace eigenspace give real orthonormal joint bases. Choose $u$ in the second basis at positive energy and distinct $v_j$ in the first with eigenvalues $\alpha_j\to\infty$. Put $w_j=v_j\otimes u$. The full tensor basis can be ordered by total energy since only finitely many pairs lie below each bound. Our vectors occur in it at energies $\alpha_j+\beta$.

For the single smooth test $a(x,y)=u(y)^2-1$ one has
\begin{equation}\label{test}
 m_{X\times Y}(a)=0,\qquad
 \mu_{w_j}(a)=\int_Y(u^2-1)^2\dm_Y>0 .
\end{equation}
Indeed $u^2\equiv1$ would force the continuous real function $u$ to be constant on connected $Y$. Compactness already gives a limit along a subsequence and \eqref{test} excludes volume in every such limit. For the asserted full limit, arithmetic QUE on $X$ gives $|v_j|^2m_X\to m_X$ by Lindenstrauss \cite[Thm.~1.4]{lin}, or by \cite[Cor.~1.4]{bl}. Testing first against products and then using uniform approximation proves the formula.
\end{proof}

\subsection{A check using a single Hecke algebra}
One may also take the norm-one spherical convention on \emph{both} surfaces in Theorem~\ref{counter}. This avoids a possible ambiguity about which Hecke systems to use for a product. Take the rational group
\[
          G=\mathrm{SL}_1(B_{26})\times\mathrm{SL}_1(B_{39})
\]
with the product of local maximal-order norm-one groups at finite places. The congruence description follows as in Section~\ref{quot} below, or from strong approximation on each factor \cite[Ch.~28]{voight}. At a prime $p\nmid 26\cdot39$ a spherical double coset is specified by two independent Cartan indices $m,n\ge0$. With Haar measures normalized by the local compacts, convolution by its indicator acts by
\[
            A_{p,m}\otimes B_{p,n}.
\]
Here the index zero is the identity on fixed vectors. In particular the algebra includes $A_{p,m}\otimes I$ and $I\otimes B_{p,n}$, and simultaneous eigenvectors for these are simultaneous eigenvectors for the full product algebra. One may include all remaining separate good places as well. The norm-one spherical operators at ramified division places act by scalars at maximal level since the local norm-one group is compact and equals its group of norm-one integral units.

Choose the two real joint bases directly for these spherical operators. They exist by the inversion argument in Section~\ref{quot}. The test \eqref{test} works verbatim, and the single-field result of \cite[Thm.~1]{st} identifies the first marginal. Thus the counterexample is available with one consistent norm-one convention throughout. The assertion about dimensions of new spaces in Section~\ref{old} uses the classical Hecke family specified there.

For background on the arithmetic input see Sarnak \cite{sarnak}. The use of arithmetic QUE in this proof identifies the first marginal. The obstruction itself needs only compactness and the joint eigenbasis. In the noncompact theory the possibility of losing mass introduces a separate issue, as in Soundararajan's work on the modular surface \cite{sound}.

\section{A connected example with no global product splitting}\label{quot}
A finite quotient can preserve the obstruction even when neither factor of the eigenfunction descends separately. We give the arithmetic and geometric details because an abstract quotient of a product need not inherit all chosen Hecke operators.

\begin{thm}\label{diag}
There is a closed connected arithmetic four-manifold $Z$, locally isometric to $\Hyp^2\times\Hyp^2$, with no nontrivial global Riemannian product decomposition, carrying a sequence of unit joint eigenfunctions of divergent total energy with a nonvolume spatial limit. The functions are odd under a residual involution. There is a closed embedded totally geodesic surface $S\subset Z$ such that, uniformly along this sequence,
\[
          \mu_{w_j}\bigl(\{z:d(z,S)<\eps\}\bigr)=O(\eps^4),
 \qquad m_Z\bigl(\{z:d(z,S)<\eps\}\bigr)\asymp\eps^2 .
\]
\end{thm}

\subsection{The two involutions}
Take the quaternion algebra $D=(-1,3)_{\Q}$ with generators $i^2=-1$, $j^2=3$, $ij=-ji$. Its norm in the basis $1,i,j,ij$ is
\[
                         a^2+b^2-3(c^2+d^2).
\]
An integral primitive zero would force $3\mid a,b$ by reduction modulo three, and then $3\mid c,d$ after division by three. Thus $D$ is a division algebra. It splits over $\R$ since the norm is indefinite. Let $\mathcal O$ be the order spanned by the displayed basis over $\mathbb Z$. Write $\Gamma(N)$ for the projective image of the norm-one units congruent to $1$ modulo $N\mathcal O$. Set
\[
          A=\Gamma(5)\backslash\Hyp^2,\qquad
          B=\Gamma(55)\backslash\Hyp^2 .
\]
These are compact congruence quotients. Indeed if $\mathcal O'$ is a maximal overorder, some $c\mathcal O'$ lies in $\mathcal O$, and the principal group of level $cN$ in $\mathcal O'$ lies in the group defining $\Gamma(N)$. A noncentral elliptic lift with trace in $\{-1,0,1\}$ cannot have trace $2$ modulo five. Both surfaces are therefore smooth.

Let $\alpha$ act on $A$ by the unit $i$, and let $\beta$ act on $B$ by $b=(2+j)^{15}$. Both units have norm one and normalize the respective level groups. The first squares to $-1$, is nonscalar modulo five and fixes a point $a_0$ since it is elliptic. For the second use
\[
                (2+j)^3=26+15j,\qquad (2+j)^5=362+209j.
\]
Thus $b\equiv1\bmod 5\mathcal O$ and $b\equiv-1\bmod 11\mathcal O$. Neither $b$ nor $-b$ is $1$ modulo $55\mathcal O$, whereas $b^2$ is. Hence $\beta$ is a nontrivial deck involution of $B\to A$ and is free.

Define $Z=(A\times B)/\langle(\alpha,\beta)\rangle$ with covering map $\pi$. The diagonal action is free. Its lattice contains $\Gamma(5)\times\Gamma(55)$ with index two. In the two projected extensions, the two coset parities of each lattice element agree. In particular the lattice is strictly smaller than the product of its projections. If $Z$ were a nontrivial Riemannian product, de Rham uniqueness \cite{derham} would identify the factors of its universal cover with the two hyperbolic planes up to permutation. The deck group of a Riemannian product is then the product of the projected deck groups, a contradiction. The finite product cover still makes the lattice reducible.

\subsection{Hecke operators on the quotient}
Use $G=\mathrm{SL}_1(D)$ here. At finite places take the open compact subgroup $K(N)$ of local norm-one order units with the indicated congruence condition. Strong approximation away from infinity applies since $G$ is simply connected, absolutely almost simple and split over $\R$ \cite[Main Thm.~28.5.3]{voight}. In particular the double quotient by $G(\Q)$ on the left and $K_\infty K(N)$ on the right, with $K_\infty$ the real maximal compact, identifies with $\Gamma(N)\backslash\Hyp^2$. A rational normalizing unit $u$ acts by right translation by $u_f^{-1}$ in the finite coordinates. Indeed left multiplication by $u\in G(\Q)$ restores the finite identity and acts by $u$ at infinity.

Outside the primes dividing the discriminant, the order index or $55$, the local pair is $(\mathrm{SL}_2(\Q_p),\mathrm{SL}_2(\mathbb Z_p))$. Each normalizing unit used above belongs to the local compact group there. Consequently the involutions commute with spherical convolution at every such place. By the Cartan decomposition, the double cosets have representatives $\operatorname{diag}(p^n,p^{-n})$ with $n\ge0$ and are stable under inversion. Their real averaging operators are self-adjoint and commute, since inversion reverses convolution and fixes the double-coset basis. These are the norm-one spherical operators in the convention of \cite[\S\S2.4--2.5]{st}.

Enlarge $K(5)\times K(55)$ by the finite components of $(i,b)$ and the rational central signs, which act trivially on the planes. This is an open compact subgroup since the new elements normalize the level and generate a finite group modulo it. The enlarged group leaves the good local factors unchanged. Its invariant functions are precisely the diagonal invariants. Thus the algebra on $Z$ contains the separate good spherical actions, and the two partial Laplacians descend. This also verifies congruence directly.

\begin{proof}[Proof of Theorem~\ref{diag}]
Each odd subspace is infinite-dimensional by antisymmetrizing functions supported in a ball disjoint from its image. The commuting operators preserve the parity decomposition. Fix a real unit odd joint eigenfunction $f$ on $A$ and choose real unit odd joint eigenfunctions $g_n$ on $B$ with energies tending to infinity. The tensors $f\otimes g_n$ are diagonal invariants and are the pullbacks of unit joint eigenfunctions $w_n$ on $Z$, since probability volume pushes forward to probability volume. They are odd under the involution induced by $(\alpha,1)$.

The function $f^2$ descends, has volume average one and has average $\int_A f^4\dm_A>1$ against every $\mu_{w_n}$ since $f(a_0)=0$. Compactness suffices to conclude. In fact the single-surface case of \cite[Thm.~1]{st} on $B$ identifies the full limit as $\pi_* (|f|^2m_A\otimes m_B)$.

The invariant submanifold $\{a_0\}\times B$ descends to the embedded totally geodesic surface $S\simeq B/\langle\beta\rangle$. Its full preimage is that same slice. The preimage of its small tube is therefore the disk of radius $\eps$ about $a_0$ times $B$. Smoothness gives $|f(a)|^2=O(d(a,a_0)^2)$ there. Integrating, and using $\|g_n\|_2=1$, proves the two tube estimates.
\end{proof}

\subsection{An infinite family and an exact local asymptotic}\label{tower}
The same construction gives a sequence of pairwise nonisometric examples, all covered by products of two closed surfaces. It also permits an exact comparison of quantum mass with volume along the exceptional surface. We give the details since the argument uses two quite different roles of the level, one for smoothness and one for the free involution.

For $a\ge1$ put
\[
  A_a=\Gamma(5^a)\backslash\Hyp^2,\qquad
  B_a=\Gamma(11\cdot5^a)\backslash\Hyp^2,\qquad
  b_a=b^{5^{a-1}} .
\]
Use the same unit $i$ on $A_a$ and the unit $b_a$ on $B_a$. If $u=1+5^k v$ with $k\ge1$ and $v\in\mathcal O$, the binomial expansion gives $u^5\in1+5^{k+1}\mathcal O$. This calculation takes place in the commutative subring generated by $v$ and the integers. It follows that
\[
 b_a\equiv 1\pmod {5^a\mathcal O},\qquad
 b_a\equiv-1\pmod {11\mathcal O}.
\]
The second congruence persists since the exponent is odd. Again $b_a$ is neither scalar sign modulo the combined level, while $b_a^2$ has the required congruence. Thus it induces a free involution over $A_a$. The action of $i$ retains an elliptic fixed point on $A_a$ and remains nontrivial modulo five. Denote the diagonal quotient by $Z_a$. The parity argument of Section~\ref{quot} excludes a global product splitting for every $a$, and the good places may be chosen independently of $a$.

\begin{prop}\label{towerprop}
The volumes of $Z_a$ tend to infinity. For each $a$ there is a real odd joint eigenfunction on $A_a$ whose zero at the chosen fixed point has order exactly one. For this choice the mass of the tubes in Theorem~\ref{diag} has order exactly $\eps^4$.
\end{prop}
\begin{proof}
The descending projective subgroups $\Gamma(5^a)$ have trivial intersection. In fact, given a lift in the level-five group, the sign of a lift congruent to one at any deeper level is forced by its residue modulo five. Membership at all levels would force all coefficients of the difference from $1$ to be divisible by every power of five. Bounded indices in the level-five group would imply eventual stabilization, impossible since the latter group is infinite. Hence $\operatorname{area}(A_a)$ tends to infinity. The covering $B_a\to A_a$ has positive degree and $\vol(Z_a)=\operatorname{area}(A_a)\operatorname{area}(B_a)/2$.

At the chosen fixed point the differential of the nonidentity orientation-preserving involution is $-I$. In normal coordinates choose an odd linear function times a radial cutoff on a small disk. This gives a smooth odd function with nonzero differential at the center. Its expansion in a joint orthonormal basis respecting parity converges in $C^1$, by the spectral theorem in Sobolev norms followed by Sobolev embedding. At least one odd real joint eigenfunction $f$ must have nonzero differential there. 

In normal coordinates $v$ about the center, $f(\exp v)=\dd f(0)v+O(|v|^3)$ by parity and the area density is $1+O(|v|^2)$. Rotating the coordinate axes to the gradient direction gives
\[
 \mu_{w_n}(S_\eps)
  =\frac{\pi|\nabla f(a_0)|^2}{4\operatorname{area}(A_a)}
       \eps^4+O_f(\eps^6),\qquad
 m_{Z_a}(S_\eps)=\frac{\pi}{\operatorname{area}(A_a)}\eps^2+O(\eps^4),
\]
where $S_\eps$ denotes the tube of radius $\eps$. Indeed the integral of $v_1^2$ on the Euclidean disk is $\pi\eps^4/4$. The equality of the tube integral upstairs and downstairs is exact for probability measures. The second factor integrates out for every $n$, so the constants are independent of the high-energy vector.
\end{proof}

In particular a subsequence of $Z_a$ has strictly increasing volumes. For a fixed member of this subsequence and the same choice of $f$, the ratio of quantum mass to tube volume divided by $\eps^2$ tends to $|\nabla f(a_0)|^2/4$, even if $\eps$ is allowed to tend to zero at an arbitrary rate with the high eigenvalue. This is a depletion of mass near a totally geodesic surface. The limiting measure itself is absolutely continuous.

\section{The set of all spatial limits}\label{class}
On each compact connected manifold $X_i$ consider the Laplacian and commuting symmetries preserving its eigenspaces and normal there. A joint space is a nonzero simultaneous eigenspace with a specified Laplace eigenvalue and specified symmetry eigenvalues. We work over $\C$. Assume for each $i$ that
\begin{equation}\label{factor}
  |v_n|^2m_i\longrightarrow m_i
  \quad\text{for every sequence of unit joint vectors with }
  \lambda(v_n)\to\infty .
\end{equation}
Here $m_i$ is probability volume. For the classical arithmetic surfaces this follows from \cite{lin,bl}. In particular the hypothesis concerns all unit vectors, even when a joint space has dimension greater than one. Convergence for one preferred basis alone would not suffice.

By expanding in tensor products of joint bases, the independent joint eigenspaces are exactly $\bigotimes_i E_{i,n}$. Pass to a subsequence so that each coordinate space is either fixed or has eigenvalue tending to infinity. This is possible since at bounded energy there are only finitely many joint spaces. Denote the fixed indices by $F$ and the growing ones by $G$, so $G\ne\varnothing$ under total divergence. Reorder the coordinates and put
\[
 H=\bigotimes_{i\in F} H_i,\qquad V_n=\bigotimes_{i\in G}E_{i,n},
 \qquad r=\limsup_{n\to\infty}\min(\dim H,\dim V_n).
\]
Subscripts on spaces and volumes denote products over index sets. An empty product is a point with function space $\C$.

\begin{thm}[Classification with multiplicity]\label{classify}
As unit vectors in $H\otimes V_n$ and subsequences vary, the set of attainable spatial limits is exactly
\begin{equation}\label{set}
 \left\{\left(\sum_{\ell=1}^{r}|h_\ell|^2\right)m_F\otimes m_G
       \ \middle|\ h_\ell\in H,\quad\sum_{\ell=1}^{r}\|h_\ell\|_2^2=1\right\}.
\end{equation}
For a prescribed sequence of unit vectors the limits are the images of the cluster points of its reduced density matrices on $H$.
\end{thm}

\begin{proof}
Write $P_E$ for orthogonal projection and $C_E(a)=P_E M_a|_E$ for compressed multiplication by $a$. For real continuous $a$ on a growing coordinate,
\begin{equation}\label{norm}
 \|C_{E_{i,n}}(a)-m_i(a)I\|
 =\sup_{\substack{v\in E_{i,n}\\\|v\|=1}}
       \left|\int a(|v|^2-1)\dm_i\right|\longrightarrow0 .
\end{equation}
The equality is the variational principle for a self-adjoint operator. A failure of convergence would select unit vectors contradicting \eqref{factor}. Real and imaginary parts give the complex case. On a product test $b=\prod_{i\in G}b_i$ the compression is a tensor product, and telescoping gives
\[
 \|C_{V_n}(b)-m_G(b)I\|\le
 \sum_{i\in G}\|C_{E_{i,n}}(b_i)-m_i(b_i)I\|
                 \prod_{k\in G\setminus\{i\}}\|b_k\|_\infty .
\]
Uniform approximation by sums of products extends convergence to all continuous $b$. This estimate has no dimension factor.

Expand $w_n=\sum_\ell h_{n,\ell}\otimes e_{n,\ell}$ in an orthonormal basis of $V_n$. Define $D_n=\sum_\ell h_{n,\ell}h_{n,\ell}^*$, where $hh^*$ is the positive rank-at-most-one operator with matrix $(h_a\overline{h_b})$ in orthonormal coordinates. The matrix $D_n$ is independent of the expansion basis, positive, of trace one and rank at most $\dim V_n$. For $a\in C(X_F)$ and $b\in C(X_G)$,
\begin{equation}\label{trace}
 \big|\mu_{w_n}(ab)-\tr(D_n C_H(a))\,m_G(b)\big|
 \le \|a\|_\infty\,\|C_{V_n}(b)-m_G(b)I\|.
\end{equation}
This follows by evaluating the tensor product of the two compressed operators on $w_n$ and replacing the second by its scalar integral.

The states on $H$ form a compact set. Along a converging subsequence the limit $D$ has rank at most $r$ by closedness of the minor equations. Write $D=\sum_{\ell=1}^r h_\ell h_\ell^*$ by spectral decomposition with zero padding. Formula \eqref{trace} identifies the limit on products and hence on all continuous functions. Conversely, infinitely many $n$ admit $r$ orthonormal vectors $e_{n,\ell}$ in $V_n$. Use $w_n=\sum_\ell h_\ell\otimes e_{n,\ell}$ there. Its reduced state is exactly $D$, proving attainability.
\end{proof}

\subsection{A finite symmetry constraint}\label{sym}
Suppose a finite group $K$ acts by factorwise isometries commuting with all the operators. Restrict to invariant vectors, retaining only indices at which such unit vectors exist. For a free action the corresponding measures push down to the quotient. With unitary irreducibles $U_\tau$, write
\[
 H=\bigoplus_\tau U_\tau\otimes M_\tau,\qquad
 V_n=\bigoplus_\tau U_\tau^*\otimes N_{\tau,n}.
\]
\begin{prop}\label{blocks}
The attainable reduced states on $H$ are precisely
\[
 D=\bigoplus_\tau \frac{I_{U_\tau}}{\dim U_\tau}\otimes D_\tau,\qquad
 D_\tau\ge0,\quad\sum_\tau\tr D_\tau=1,
\]
subject to the condition that infinitely many \emph{common} indices $n$ satisfy
$\rank D_\tau\le \dim N_{\tau,n}$ for every $\tau$.
\end{prop}
\begin{proof}
Schur's lemma \cite{serre} identifies the invariant line in $U_\tau\otimes U_\tau^*$ with the identity, of Hilbert norm $\sqrt{\dim U_\tau}$, and excludes unmatched irreducibles. An invariant vector is a sum of these normalized identities tensored with matrices $T_{\tau,n}:N_{\tau,n}^*\to M_\tau$. Tracing out $V_n$ kills the cross terms and yields the displayed blocks with $D_{\tau,n}=T_{\tau,n}T_{\tau,n}^*$. For every nonzero limit block a nonvanishing minor of maximal rank stays nonzero eventually on the same converging subsequence. Conversely factor each $D_\tau$ by spectral decomposition on the common indices. The resulting invariant vector has squared norm $\sum_\tau\tr D_\tau=1$.
\end{proof}

For instance, if $K$ has order two, $H$ contains both characters and $V_n$ alternates between the two character lines, each separate upper limit of multiplicities is one. No invariant sequence can produce a limiting state with both blocks positive. A state describes more than its spatial observations, as the next two sections illustrate.

\subsection{A uniform comparison for varying tests}\label{vary}
The preceding proof was formulated for a subsequence of fixed joint spaces. A uniform estimate is useful both for counting and for understanding the regularity required of observables. Equip $X=\prod X_i$ with the sum of the factor distances. For probability measures on a compact metric space $M$ define
\[
 d_{\mathrm{BL}}(\mu,\nu)=
 \sup_{\substack{a:M\to\R\\ \|a\|_\infty\le1,\;\operatorname{Lip}(a)\le1}}
                |\mu(a)-\nu(a)|.
\]
This metric induces weak convergence. The test class is compact in the uniform norm by Arzel\`a--Ascoli, and Lipschitz functions span a dense subspace of $C(M)$. Define for a joint space $E$ on $X_i$
\[
   q_i(E)=\sup_{\substack{v\in E\\\|v\|=1}}
                  d_{\mathrm{BL}}(|v|^2m_i,m_i).
\]
The hypothesis \eqref{factor} implies $\sup_{\lambda(E)>L}q_i(E)\to0$ as $L\to\infty$, by choosing almost maximizing unit vectors. At zero energy $q_i(E)=0$.

\begin{prop}[A marginal bound without a dimension loss]\label{BL}
Let $w$ be any unit vector in $\bigotimes_i E_i$ and let $J$ be any set of coordinates. Write $\mu_{w,J}$ for its marginal on $X_J$. Then
\begin{equation}\label{blbound}
 d_{\mathrm{BL}}\bigl(\mu_w,\mu_{w,J}\otimes m_{J^c}\bigr)
                       \le \sum_{i\notin J}q_i(E_i).
\end{equation}
For $J=\varnothing$ and fixed spaces $E_i$, the supremum of the left side over $w$ is at least $\max_i q_i(E_i)$.
\end{prop}
\begin{proof}
Fix a test $a$ in the defining class. Let $P_i a$ denote its average in the $i$th variable, extended constantly in that variable. The averaging operators commute and preserve both norms in the definition. Fix all coordinates other than $i$, denoted together by $y$. The slice $w_y$ belongs to $E_i$, since $w$ is a finite linear combination of product vectors. For $w_y\ne0$ use its normalization in the definition of $q_i(E_i)$. For a zero slice the integrand below is zero. In either case
\[
 \left|\int_{X_i}(a-P_i a)(x,y)|w_y(x)|^2\dm_i(x)\right|
                \le q_i(E_i)\|w_y\|_2^2.
\]
Integrating over $y$ gives $|\mu_w(a-P_i a)|\le q_i(E_i)$. Apply this successively to the averages of $a$ in the preceding coordinates of $J^c$. The final average has integral against $\mu_w$ equal to the integral of $a$ against $\mu_{w,J}\otimes m_{J^c}$. This proves \eqref{blbound}. For the reverse lower bound on the supremum, use a simple tensor and a test depending only on a coordinate attaining the maximum.
\end{proof}

For example, any bound $q_i(E)\le R_i(\lambda(E))$ for positive energies transfers with the sum of the $R_i$. There is no need for a restriction on the Schmidt ranks or the ratio of the partial eigenvalues. The assertion is a transfer statement. We do not assume a polynomial rate of arithmetic QUE.

\subsection{Finite tests and a separation margin}\label{finitetest}
For a fixed orthonormal basis $u_1,\ldots,u_m$ of $H$, the spatial density of $D$ is
\[
                 \rho_D(x)=\sum_{a,b=1}^m D_{ab}u_a(x)\overline{u_b(x)} .
\]
Thus comparison of states as spatial measures reduces to a finite number of moments. Let $\mathcal W$ be the real span of $1$ and the real and imaginary parts of $u_a\overline{u_b}$. If two densities in this space agree against a basis of $\mathcal W$, their difference is orthogonal to itself. Taking an orthonormal basis $p_1,\ldots,p_s$ of the mean-zero part gives the identity
\[
 \|\rho_D-1\|_2^2=
       \sum_{j=1}^s\big|\tr(D C_H(p_j))\big|^2 .
\]
This formula requires no independence among the products of the $u_a$. These moments separate spatial densities. Two states with the same density give identical moments.

More precisely, for a nonzero finite-dimensional $H$ of smooth functions define
\[
 \gamma(H)=\min_{\substack{D\ge0\\\tr D=1}}\|\rho_D-1\|_2.
\]
There is a dual description
\begin{equation}\label{dual}
 \gamma(H)=\max_{\substack{p\in\mathcal W,\ m_F(p)=0\\\|p\|_2\le1}}
                            \lambda_{\min}(C_H(p)).
\end{equation}
For any minimizing density $\rho_*$, evaluating the Rayleigh minimum against its state and using Cauchy--Schwarz gives the upper bound. If $\gamma(H)=0$, take $p=0$. Otherwise take $p=(\rho_*-1)/\gamma(H)$. Differentiating the squared distance at $\rho_*$ along each segment in the convex image of the state space gives $\int p\rho_D\dm_F\ge\gamma(H)$ for all states. This proves \eqref{dual}. The calculation concerns the full convex state space. A rank constraint such as \eqref{set} can cut out a nonconvex subset, and the dual identity need not describe the distance to that smaller set.

\section{Why a positive partial energy cannot be hidden}\label{rigidity}
A fixed marginal of a tensor need only be a sum of squares. A topological argument for a single eigenfunction would therefore miss the central difficulty. The following local fact is the negative-curvature harmonic-map obstruction of Bryant \cite{bry,bry2}. We give a direct proof to make clear that no conformality assumption is required.

\begin{lem}[Hyperbolic sum of squares]\label{brylemma}
On a nonempty open subset of a surface of curvature $-1$, finitely many real functions $f_1,\ldots,f_N$ solving $\Delta f_a=\lambda f_a$ at a common $\lambda>0$ cannot satisfy $\sum_a f_a^2=1$.
\end{lem}
\begin{proof}
Work in a half-plane chart, with $\Delta=-y^2(\partial_x^2+\partial_y^2)$. Set
\[
 R_m=iy\partial_x+y\partial_y+m,\qquad
 L_m=-iy\partial_x+y\partial_y-m.\]
For $m\ge0$ put $c_m=\sqrt{\lambda+m(m+1)}$. Let $F_0=(f_a)_{a=1}^N$ and $F_{m+1}=R_m F_m/c_m$. The identities
\[
 L_1R_0=-\Delta,\qquad L_{m+1}R_m-R_{m-1}L_m=-2m
\]
follow from $[y\partial_y,iy\partial_x]=iy\partial_x$. Induction, using $c_m^2-c_{m-1}^2=2m$, gives $L_{m+1}F_{m+1}=-c_m F_m$.

Use the Hermitian inner product linear in its first argument and put $g_{ab}=\langle F_a,F_b\rangle$. By the weighted product rule, for $b\ge1$,
\begin{equation}\label{raise}
 R_{a-b}g_{ab}=c_a g_{a+1,b}-c_{b-1}g_{a,b-1}.
\end{equation}
In fact the second term is $\langle F_a,L_b F_b\rangle$. Reality of $F_0$ gives $0=R_0g_{00}=2c_0g_{10}$. Also
\[
             L_1g_{m+1,m}=c_m(g_{m+1,m+1}-g_{mm}).
\]
Starting at $g_{00}=1$, the last identity and \eqref{raise} on the diagonal prove successively that $g_{mm}=1$ and $g_{m+1,m}=0$ for all $m$.

For $A_0=1$, $A_{m+1}=c_m A_m$, set
\[
                Q_k(m)=\frac{A_{m+k}}{A_m}g_{m+k,m}.
\]
Equation \eqref{raise} gives the exact finite difference
\[
        Q_{k+1}(m)-Q_{k+1}(m-1)=R_k Q_k(m)\qquad(m\ge1).
\]
Since $Q_1=0$, induction by discrete summation shows that $Q_k$ is a polynomial in $m$ of degree at most $k-1$ with smooth coefficients for $k\ge1$. Indeed $R_k$ acts only on the coefficients, and summation raises degree by at most one. At a fixed point, $A_{m+k}/A_m\sim m^k$ for fixed $k$, hence $g_{m+k,m}=O_k(m^{-1})$. The Gram matrix of $F_m,\ldots,F_{m+N}$ at this point tends to $I_{N+1}$, yet has rank at most $N$. This contradiction proves the lemma.
\end{proof}

For comparison, if $F_0$ as above existed then $\Delta |F_0|^2=2\lambda-2|\dd F_0|^2=0$. Thus the map into the unit sphere would be harmonic with constant positive energy density, as in \cite[\S\S3.5, 3.7]{bry2}. The proof also applies to complex squares $|u|^2$ by separating real and imaginary parts.

\begin{cor}[One test for a whole eigenspace]\label{sep}
For each positive Laplace eigenspace $E$ on a closed hyperbolic surface $M$ there is a smooth real mean-zero function $a_E$, invariant under all isometries of $M$, and a number $\delta_E>0$ such that
\[
                   C_E(a_E)\ \ge\ \delta_E I .
\]
The same lower bound holds on the first marginal of every unit vector in $E\otimes V$ for any Hilbert space $V$.
\end{cor}
\begin{proof}
Let $\mathcal C_E$ be the image of the positive trace-one matrices on $E$ under the density map $D\mapsto\rho_D$, defined by
$\int a\rho_D\dm_M=\tr(D C_E(a))$. This is a compact convex set in a finite-dimensional real space of smooth functions spanned by products of eigenfunctions. Its elements are finite sums of squared moduli of elements of $E$. By Lemma~\ref{brylemma}, $1\notin\mathcal C_E$. Take the unique closest point $\rho_*$ to $1$ in $L^2(m_M)$. Isometries preserve the problem and hence fix $\rho_*$. For $a_E=\rho_*-1$, differentiation along the segment from $\rho_*$ to $\rho$ gives
\[
           \int a_E\rho\dm_M\ \ge\ \|a_E\|_2^2=:\delta_E>0
           \qquad(\rho\in\mathcal C_E).
\]
Testing rank-one states gives the operator inequality. Tensoring it with $I_V$ proves the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
If the right side of \eqref{iff} fails, discreteness gives a subsequence with one fixed positive eigenvalue. Corollary~\ref{sep} separates its measures from volume. Conversely, from any subsequence extract one with each joint space fixed or growing as in Theorem~\ref{classify}. Every fixed coordinate has energy zero, hence contributes only constants. Formula \eqref{set} gives volume as the sole cluster point, proving convergence.
\end{proof}

The same criterion holds on a free finite quotient for invariant vectors with the indicated lifted joint properties. Indeed on invariant measures a test has the same integral as its finite group average, which descends. Convergence to volume downstairs is therefore equivalent to convergence to volume upstairs.

\section{When multiplicity changes the spatial density}\label{old}
For the full classical good Hecke family on $X_D$, level one has no old space at positive energy. Multiplicity one in the quaternionic newform decomposition \cite[\S6.2, following (6.2)]{hm} gives one-dimensional joint spaces. The two-half-plane description there agrees with the norm-one quotient on the upper half-plane by the norm theorem for indefinite Eichler orders over $\Q$ \cite[Cor.~28.6.4]{voight}. Thus the product of the two maximal-order examples has only tensor eigenlines for this choice of algebra. This assertion imposes no simplicity on the Laplacian alone.

At higher level let $X_D(N)$ denote the analogous norm-one Eichler quotient of level $N$ coprime to $D$. The degeneracy pullbacks of a positive-energy level-one newform to level $p^k$ span a common good Hecke space of dimension $k+1$ by \cite[\S6.2]{hm}. The pullbacks preserve the eigenvalue and intertwine the correspondences away from $Dp$. In this setting one can observe a genuinely mixed density.

\begin{lem}\label{quad}
For three linearly independent real eigenfunctions $f_1,f_2,f_3$ with a common eigenvalue on a connected hyperbolic surface, the six products $f_i f_j$, $i\le j$, are linearly independent over $\R$.
\end{lem}
\begin{proof}
Diagonalize a proposed nonzero real quadratic relation and absorb the nonzero absolute coefficients by rescaling. A semidefinite relation contradicts independence. An indefinite rank-two relation factors, and one linear factor must vanish on an open set. Eigenfunctions are real analytic by analytic elliptic regularity \cite{mn}, so that factor vanishes everywhere. In rank three the relation has the form $u^2+v^2=w^2$ with $u,v,w$ independent. Applying the Laplacian and cancelling eigenvalue terms gives $|\dd u|^2+|\dd v|^2=|\dd w|^2$. On a ball where $w\ne0$ put $(u,v)=wF$ with $|F|=1$. The left side becomes $|\dd w|^2+w^2|\dd F|^2$. Thus $F$ is constant on the ball, again contradicting independence by analytic continuation.
\end{proof}

\begin{ex}[A spatial rank distinction]\label{rankex}
Use $p=5$. On $X_{39}(25)$ take a real orthonormal basis $f_1,f_2,f_3$ of the old space of a fixed nonconstant level-one newform. On $X_{26}(5)$ choose real orthonormal pairs $e_{n,1},e_{n,2}$ from the old spaces of level-one forms of growing eigenvalue. Then
\[
       w_n=\frac{(f_1+i f_2)\otimes e_{n,1}+f_3\otimes e_{n,2}}{\sqrt3}
\]
are unit joint eigenfunctions. Their first marginal has density
$\rho=(f_1^2+f_2^2+f_3^2)/3$ for every $n$, and the limit is this marginal times volume on the second surface by \eqref{trace}. No vector $h$ in the complex span of this triple has $|h|^2=\rho$. Indeed writing its coefficients as $a+ib$ gives the real quadratic matrix $aa^\top+bb^\top$ of rank at most two. By Lemma~\ref{quad} equality would force that matrix to equal $I_3/3$.
\end{ex}

More generally the least number of complex squares needed in this three-dimensional space for a nonzero density with real positive semidefinite matrix $Q$ is $\lceil\rank(Q)/2\rceil$. Necessity follows from the rank bound, and sufficiency by pairing the real squares from a spectral decomposition. This explains why the rank in \eqref{set} is a constraint on a representing state. The spatial density can forget imaginary matrix entries.

\subsection{Topology of the limits at maximal order}\label{top}
We now describe all the accumulation levels of the set of spatial limits in the simple case. Suppose each of the $d$ factors is one of the two maximal-order surfaces of Theorem~\ref{counter}, with the full classical good-prime algebra. Choose one real unit generator of every joint line. Let $\mathcal P_i$ be the set of positive-energy lines, given the discrete topology, and adjoin a point $\infty$ with cofinite neighborhoods. Define
\[
  K_i=\mathcal P_i\cup\{\infty\},\qquad
  \sigma_i(L)=|v_L|^2m_i,\qquad \sigma_i(\infty)=m_i.
\]
The constant line has deliberately been omitted from $\mathcal P_i$, since it would give a second name for the same density as $\infty$. Put $K=\prod_i K_i$ and let $K^{[j]}$ consist of the tuples with at least $j$ infinite entries.

\begin{thm}\label{cantor}
The map $k\mapsto\bigotimes_i\sigma_i(k_i)$ restricts to a homeomorphism of $K^{[1]}$ onto the spatial quantum limits of the joint basis. For $1\le j\le d$, the accumulation points of the image of $K^{[j]}$ are exactly the image of $K^{[j+1]}$, where $K^{[d+1]}=\varnothing$. In particular the set is countable and compact, with volume alone at the last nonempty stage.
\end{thm}
\begin{proof}
Each coordinate map is continuous at infinity by \eqref{factor} since finitely many lines lie below any energy bound. It is injective. Indeed if two real generators have the same square then on a ball where one is nonzero they agree up to a fixed sign. Analyticity gives equality up to that sign globally. No nonconstant real generator has constant square. Taking marginals proves injectivity of the product map, and continuity follows by product approximation. Compactness and the Hausdorff property give a homeomorphism onto its image.

Every high-energy sequence admits a subsequence with one coordinate diverging, and after extraction all other coordinates are fixed or diverging. Constant coordinates can be represented by $\infty$. Conversely, keep the finite lines in a tuple of $K^{[1]}$ and choose lines tending to infinity independently in the other slots. This produces a subsequence of the total-energy ordered basis after a further extraction if necessary.

A tuple with exactly $j$ infinite entries is isolated in $K^{[j]}$ by fixing its finite entries. A tuple with more than $j$ infinite entries is a limit of distinct tuples in $K^{[j]}$, obtained by replacing one infinite entry with a sequence of distinct positive lines. This proves the assertion about accumulation points.
\end{proof}

Multiplicity changes even the cardinality of the set of limits. To see this on a single basis, take the old spaces of Example~\ref{rankex}. Choose numbers $t_n\in[0,1]$ having every point of that interval as a subsequential limit, for example by concatenating the grids of mesh $1/k$. Use in each successive growing space the vector
\[
             \sqrt{t_n}\, f_1\otimes e_{n,1}
                      +\sqrt{1-t_n}\, f_2\otimes e_{n,2}.
\]
Take distinct increasing high energies. These unit vectors are mutually orthogonal and may be completed to a joint basis by separate completions in the joint spaces. By \eqref{trace} its limits include all densities $t f_1^2+(1-t) f_2^2$ times volume on the growing factor. These densities are distinct by Lemma~\ref{quad}. This gives an uncountable set of limits in one basis, while Theorem~\ref{count} still gives a zero proportion of vectors at any fixed positive discrepancy.

\section{Energy shares and phase space}\label{micro}
Assume in addition that in each growing factor all unit joint eigenvectors have Liouville microlocal limit at their own wavelength, as in \cite{lin,bl} for the classical surface examples. Write $\ell_i$ for probability Liouville measure on $S^*X_i$ and pass to a subsequence on which
\[
 \Lambda_n=\sum_i\lambda_{in},\qquad h_n=\Lambda_n^{-1/2},\qquad
 \lambda_{in}/\Lambda_n\to t_i,\qquad D_n\to D.
\]
Here $D_n$ is the fixed-coordinate state in \eqref{trace}. Write $s_c(x,\xi)=(x,c\xi)$ and $z(x)=(x,0)$ for the zero section.

\begin{prop}\label{microprop}
The semiclassical measure at scale $h_n$ is
\[
     z_*(\rho_D m_F)\ \otimes\
                 \bigotimes_{i\in G}(s_{\sqrt{t_i}})_*\ell_i .
\]
In particular a growing coordinate of zero limiting share has volume in position and zero covector.
\end{prop}
\begin{proof}
Use local left quantization with product charts and cutoffs. We recall the standard calculus and compactness of defect measures for normalized Laplace eigenfunctions \cite[Chs.~4--5]{zw}. For a tensor of smooth compactly supported symbols the product quantization factors. In a growing coordinate with $t_i>0$ put $h_{in}=\lambda_{in}^{-1/2}$. Changing frequency variables gives the symbol $a(x,(h_n/h_{in})\xi)$ at scale $h_{in}$. These symbols converge in the smooth topology on a fixed compact set to $a(x,\sqrt{t_i}\xi)$. Uniform $L^2$ boundedness of quantization in terms of symbol seminorms and the factor hypothesis give scalar compression as in \eqref{norm}, using Hermitian and skew-Hermitian parts for a general operator.

If $t_i=0$, subtract $a(x,0)$. The difference can be written $\sum_\nu b_\nu(x,\xi)\xi_\nu$ with bounded order-zero symbols. Use Taylor's formula near the origin and divide by $|\xi|^2$ away from it, multiplying by $\xi_\nu$ in the numerator. In left quantization each differentiated term acts first by $h_n D_{x_\nu}$ on the localized input. On the whole partial eigenspace its norm after the order-zero operator is $O(h_n(1+\sqrt{\lambda_{in}}))=o(1)$ by the gradient identity. This includes derivatives of the fixed cutoffs. What remains is multiplication by $a(x,0)$, to which \eqref{norm} applies on growing factors. On fixed factors retain the actual multiplication compression.

Tensoring the estimates and taking the fixed-coordinate trace gives the displayed formula on tensor tests. All limiting measures are supported on the unit cosphere by the eigenvalue equation. Tensor tests separate points there and span a uniformly dense algebra on this compact set, which identifies the measure.
\end{proof}

There is a distinction even when \eqref{iff} holds. If $d\ge2$, the limit above fixes every squared covector length $|\xi_i|^2=t_i$. Liouville measure on the full unit cosphere assigns zero mass to this simultaneous level set, by spherical measure in each cotangent fiber. Thus uniform spatial mass coexists with a singular phase-space limit. For the zero-momentum product construction compare \cite[\S1.1]{hpt}.

\section{Counting exceptional eigenfunctions}\label{counts}
Let $\mathcal B$ be any complete joint orthonormal basis on the product of $d\ge2$ surfaces in Theorem~\ref{main}. Let $d_w$ be any metric inducing weak convergence on probability measures on $X$. Write
\[
 N_{\mathcal B}(T,\eps)=
 \#\{w\in\mathcal B:\lambda(w)\le T,\ d_w(\mu_w,m_X)\ge\eps\}.
\]
For an index set $J$ let $W_J(T)$ count the entire Laplace spectrum of $X_J$ up to $T$, with multiplicity. Weyl's law \cite{weyl} gives
\begin{equation}\label{weyl}
 W_J(T)\sim c_J T^{|J|},\qquad
 c_J=\frac{1}{|J|!}\prod_{i\in J}\frac{\operatorname{area}(X_i)}{4\pi}.
\end{equation}
Areas in this formula are geometric. We set $W_J(T)=0$ for $T<0$ and $W_\varnothing(T)=1$ for $T\ge0$.

\begin{thm}\label{count}
For every $\eps>0$, $N_{\mathcal B}(T,\eps)=O_\eps(T^{d-1})$ uniformly in the basis. For all sufficiently small fixed $\eps>0$ the order is exactly $T^{d-1}$. More generally, for each $1\le s\le d$ there is a smooth real mean-zero test $a$ such that for all sufficiently small fixed $\eta>0$,
\begin{equation}\label{allpowers}
   \#\{w\in\mathcal B:\lambda(w)\le T,\ \mu_w(a)\ge\eta\}
                    \asymp_\eta T^{d-s}
\end{equation}
uniformly in the basis.
\end{thm}
\begin{proof}
There exists $L=L(\eps)$ such that every exceptional joint vector has some partial eigenvalue in $(0,L]$. Otherwise choose exceptions avoiding $(0,n]$ in every coordinate. Some coordinate must be positive since a constant has zero discrepancy, so total energies diverge, contradicting \eqref{iff}. Counting the finite possibilities in each bounded factor with multiplicity and applying \eqref{weyl} to the rest gives the upper bound.

Fix a positive eigenspace $E$ on the first surface. By Corollary~\ref{sep} the marginal of every unit vector with this partial energy has a fixed positive discrepancy on $a_E$. The corresponding closed subset of probability measures is compact and excludes volume, so its distance from volume is positive. There are exactly $(\dim E)W_{\{2,\ldots,d\}}(T-\lambda_E)$ basis vectors in this window. Completeness and diagonalization of the partial Laplacians ensure this count independently of all symmetry multiplicities.

For \eqref{allpowers}, take positive eigenspaces $E_i$ on the first $s$ surfaces and $a=\prod_{i=1}^s a_{E_i}$. On the window fixing these spaces the compression is bounded below by $\prod_i\delta_{E_i}$ times the identity by tensor positivity. Equation \eqref{weyl} gives the lower bound. Conversely if any of the first $s$ eigenvalues is sufficiently large then the corresponding compressed factor has small norm by \eqref{norm} and zero mean. If it is zero, its compression vanishes. Thus all $s$ eigenvalues must be positive and bounded, yielding the upper bound.
\end{proof}

The quotient $Z$ exhibits the same order $T$ for small fixed discrepancy. The upper bound follows either by counting upstairs or by pulling back a weakly continuous discrepancy through $\pi_*$. For the lower bound fix \emph{any} positive eigenspace $E$ of $A$. Let $E^\pm$ be its parity spaces and $U^\pm(R)$ the analogous spectral windows up to $R$ on $B$. At first energy $\lambda_E$ the total window up to $T$ pulls back to
\[
 (E^+\otimes U^+(T-\lambda_E))\oplus
 (E^-\otimes U^-(T-\lambda_E)).
\]
Even functions on $B$ come from the smooth quotient by the free involution. Weyl's law there and subtraction from the count on $B$ give
$\dim U^\pm(R)\sim \operatorname{area}(B)R/(8\pi)$. Hence the displayed window has dimension asymptotic to $(\dim E)\operatorname{area}(B)T/(8\pi)$. Every vector in it satisfies the same lower bound on the descending test $a_E$. This lower bound uses only the partial Laplacians.

One can even force the latter conclusion for every Laplace basis after a generic choice of invariant metric. Replace the metric on $A$ by $g_A/\rho$, $\rho>0$. Then the total operator is $\rho\Delta_A+\Delta_B$, and probability volumes are unchanged. Exclude the countably many positive values $(\mu'-\mu)/(\lambda-\lambda')$ for spectral pairs with $\lambda\ne\lambda'$. The total eigenvalue then determines both partial eigenvalues. Every Laplace basis on $Z$ is a partial Laplace basis for this metric. The unscaled counterexample in Theorem~\ref{diag} needs no such choice.

\subsection{An exact counting formula for tensor bases}
Fix orthonormal joint bases $(v_{i,k})_{k\ge1}$ on the factors ordered by energy, and their tensor basis $\mathcal T$. Write $\nu_{i,k}=|v_{i,k}|^2m_i$ and add one symbol $\infty$ with $\nu_{i,\infty}=m_i$. For any continuous discrepancy $\mathcal D$ on the space of probability measures, nonnegative and vanishing at $m_X$, define
\[
       b(k_1,\ldots,k_d)=\mathcal D\Big(\bigotimes_i\nu_{i,k_i}\Big)
 \quad\text{on}\quad (\N\cup\{\infty\})^d .
\]
Here $\N=\{1,2,\ldots\}$ and each coordinate has the one-point compactification topology. By \eqref{factor} and product approximation, $b$ is continuous. Its range is countable and compact. Call $\eps>0$ regular if it is outside this range.

\begin{thm}\label{coefficient}
At a regular threshold there is a finite disjoint partition of the exceptional tuples into sets obtained by fixing some indices and requiring all others to exceed a common integer $M$. For a cell with fixed indices $F$ and values $k_F$, put $G=F^c$ and $e_F=\sum_{i\in F}\lambda(v_{i,k_i})$. Its exact contribution up to energy $T$ is
\begin{equation}\label{incl}
 \sum_{J\subseteq G}(-1)^{|J|}
 \sum_{l_J\in\{1,\ldots,M\}^{J}}
 W_{G\setminus J}\left(T-e_F-\sum_{i\in J}\lambda(v_{i,l_i})\right).
\end{equation}
If the exceptional set is nonempty, let $s$ be the smallest number of finite coordinates of any exceptional tuple in the compactified space. Then the count is asymptotic to
\[
 T^{d-s}\!
 \sum_{\substack{F\subseteq\{1,\ldots,d\}\\|F|=s}}
 c_{F^c}\ \#\{k_F\in\N^F:b(k_F,\infty_{F^c})>\eps\},
\]
with a finite positive coefficient.
\end{thm}
\begin{proof}
The indicator of $b>\eps$ is continuous and takes only two values. Each point has a neighborhood on which it is constant, fixing finite coordinates and excluding finite initial segments on the others. A finite subcover and a common bound $M$ for all fixed entries and exclusions suffice. Partition each coordinate into the first $M$ singletons and the remaining tail, which includes $\infty$. The product partition refines the cover. On finite tuples the energy constraint on a cell gives \eqref{incl} by inclusion-exclusion. Each cell contributes asymptotically $c_G T^{|G|}$ since terms with $J\ne\varnothing$ are lower order. A tuple with a minimal number of finite coordinates cannot have a finite entry above $M$, since replacing it by $\infty$ would preserve exceptionality. Thus minimal tuples correspond exactly to the cells with the most free coordinates.
\end{proof}

For two surfaces and a sufficiently small regular threshold for $d_w(\,\cdot\,,m_X)$, let $n_i$ count the exceptional choices on factor $i$ when the other coordinate is at infinity. The coefficient of $T$ is
$(n_1\operatorname{area}(X_2)+n_2\operatorname{area}(X_1))/(4\pi)$.
The formula counts basis vectors with multiplicity. It does not require an effective rate in the one-factor theorem.

\section{Infinitely many independent limits in every basis}\label{many}
The previous counts show how many exceptional vectors occur. An independent geometric argument shows that the limiting measures themselves cannot lie in a finite-dimensional space. It works even for bases diagonalizing only the partial Laplacians.

\begin{lem}\label{diagspan}
For a closed hyperbolic surface $M$ and a Laplace eigenspace $E$, let
$p_E(x)=\sum_{e\in\mathcal B_E}|e(x)|^2$ for any probability-orthonormal basis of $E$. The functions $p_E$ span an infinite-dimensional space modulo constants.
\end{lem}
\begin{proof}
Write $M=\Gamma\backslash\Hyp^2$ and let $r(x)$ be the least nonidentity displacement of a lift of $x$. Locally this is a minimum of finitely many continuous functions by proper discontinuity. It is nonconstant. Indeed, on a relatively compact lifted disk a constant minimum would cover the disk by finitely many level sets of nonidentity displacements. Each is empty or has empty interior since the displacement of a nonidentity deck transformation is nonconstant and analytic. Indeed the transformation moves some point at infinity, and along a ray to this point the displacement tends to infinity.

Choose arbitrarily many values $r(x_1)<\cdots<r(x_q)$. For each $j$ choose a smooth nonnegative radial profile $k_j$ compactly supported away from zero, positive at $r(x_j)$ and, if $j<q$, supported below $r(x_{j+1})$. Periodize to obtain
\[
       K_j(x,y)=\sum_{\gamma\in\Gamma}
                  k_j(d(\widetilde x,\gamma\widetilde y)).
\]
The matrix $(K_j(x_i,x_i))_{i,j}$ is triangular with strictly positive diagonal. Hence these diagonal functions are independent.

For completeness, the spectral step is the compact pre-trace argument \cite[\S10]{marklof}. The kernel is smooth and acts by a scalar on every $E$. Unfolding reduces this assertion to circular means of a lifted eigenfunction. At radius $r$ the mean $u$ satisfies
$u''+\coth(r)u'+\lambda u=0$ with $u(0)=e(x)$ and $u'(0)=0$. Uniqueness at zero follows by integrating $(\sinh(r)u')'=-\lambda\sinh(r)u$ twice, giving a contraction for zero initial data on a sufficiently short interval. Thus the mean is $e(x)$ times a function of $r,\lambda$ alone. The constant converting area to probability volume enters only the scalar.

Expanding the kernel in a product eigenbasis yields on the diagonal a uniformly convergent sum of scalar multiples of $p_E$. Indeed smoothness gives convergence in arbitrarily high Sobolev norms by applying powers of the product Laplacian, hence uniform convergence. A finite-dimensional span would be closed and contain all the independent diagonals above, which is impossible. Removing constants costs at most one dimension.
\end{proof}

\begin{thm}\label{manythm}
Every complete orthonormal basis diagonalizing the partial Laplacians on a product of at least two closed hyperbolic surfaces, or on the quotient $Z$ of Theorem~\ref{diag}, has spatial quantum limits with infinite-dimensional linear span. This includes each joint Hecke basis.
\end{thm}
\begin{proof}
Fix an eigenspace $E$ on the first surface and average the basis measures with this first eigenvalue and remaining energy in $(T,2T]$. On the product their first marginal is exactly $p_E m_1/\dim E$, by evaluating the trace in a product basis. The window is nonempty for large $T$ by Weyl's law. On $Z$ first lift the measures to invariant probability measures upstairs. The parity window calculation in Section~\ref{counts} weights $p_{E^+}$ and $p_{E^-}$ by the corresponding dimensions on $B$ in $(T,2T]$. These weights are asymptotically equal, so the first marginal again tends to $p_E m_A/\dim E$.

Each limiting average marginal belongs to the closed convex hull of marginals of subsequential limits. Indeed a separating continuous test would bound all individual marginal integrals eventually on the same side, by compactness and extraction of a contradicting subsequence. The averages would obey the same bound. In the quotient case lifting is continuous and linear on measures, by testing with the average over the finite fiber. If the original limits had finite-dimensional span, their lifted marginals would lie in a finite-dimensional weakly closed space. This contradicts Lemma~\ref{diagspan} as $E$ varies.
\end{proof}

For the Hecke systems above, the criterion \eqref{iff} and the exceptional counts locate these many limits inside a set of basis vectors of density zero at any fixed positive discrepancy. Total energy alone permits this phenomenon. The geometry of the lattice and the behavior of each partial spectrum determine whether the product argument applies.

\section{The energy of an arithmetic factor}\label{arblocks}
So far the independent building blocks have mainly been surfaces. We now give a class of compact congruence quotients for which the correct splitting is arithmetic. A single building block can have several geometric directions. We first give the abstract result, then verify the adelic hypotheses and count the exceptional vectors for coupled levels.

\subsection{Products of irreducible quotients}
For $1\le a\le q$ let $M_a$ be a closed connected manifold of the form
\[
 M_a=\Gamma_a\backslash
       \left((\Hyp^2)^{r_a}\times(\Hyp^3)^{s_a}\right),
 \qquad r_a\ge1,\quad s_a\ge0.
\]
Here $\Hyp^j$ has constant curvature $-1$ and the group acts through the connected isometry groups of the indicated factors. The lattice is irreducible in the sense that its projection to every nonempty proper subproduct is dense. For a single geometric factor there is no projection condition. Use all partial Laplacians $\Delta_{a,v}$ of this quotient. The index $v$ ranges over the geometric factors within $M_a$. Each partial operator is symmetric and nonnegative by integration by parts, and their sum is elliptic. They commute on smooth functions and hence are simultaneously diagonalizable on the finite eigenspaces of their sum.

Write
\[
 L_a=\sum_v\Delta_{a,v},\qquad
 \Lambda_a(w)=\sum_v\lambda_{a,v}(w),\qquad
                 L=\sum_{a=1}^q L_a .
\]
We include commuting normal symmetries preserving the partial eigenspaces, acting independently on the $M_a$. Assume \eqref{factor} on each $M_a$ with $L_a$ as the energy, for joint vectors of these symmetries and \emph{all} $\Delta_{a,v}$. For the moment this is simply a hypothesis. Suppose $K$ is a finite group acting freely on $M=\prod_a M_a$ through factorwise isometries which preserve the partial operators and commute with the chosen symmetries. Let $Y=M/K$. We allow $K$ to be trivial. The individual actions on $M_a$ need not be free or faithful.

\begin{thm}[Criterion for several arithmetic factors]\label{blockcrit}
For a sequence of joint unit eigenfunctions on $Y$ with total energy tending to infinity, the following are equivalent.
\begin{enumerate}
\item The spatial measures tend to probability volume on $Y$.
\item For every $a$ and every $R>0$, only finitely many terms have $0<\Lambda_a(w)\le R$.
\end{enumerate}
If the second condition fails, there is a single smooth real mean-zero test on $Y$ and a subsequence on which its mass integrals have a common strictly positive lower bound. The set of limits is obtained from \eqref{set} and Proposition~\ref{blocks} by grouping coordinates according to the $M_a$ and pushing forward to $Y$.
\end{thm}

\begin{proof}
The classification and sufficiency follow by applying Section~\ref{class} on $M$ and restricting to $K$-invariants. A fixed zero block consists of constants by connectedness. We prove the necessity in two steps.

First, a nonzero joint eigenvector on $M_a$ with $\Lambda_a>0$ has $\lambda_{a,v}>0$ for every $v$. Otherwise integration by parts gives zero gradient in the $v$ direction. The lift of the function to the product of hyperbolic spaces is independent of that variable. It is a continuous function on the remaining subproduct invariant under the lattice projection. If the subproduct is nonempty, density and transitivity force constancy. If it is empty, constancy already follows from the zero gradient. Both cases contradict positive total energy on $M_a$.

Second, fix a nonzero simultaneous partial Laplace space $E$ on this factor with positive energy sum. This space is finite-dimensional by ellipticity of $L_a$. Choose a two-dimensional direction $v$, possible by $r_a\ge1$. If a trace-one state on $E$ gave constant density, write that density as a finite sum of squares, lift locally and fix the coordinates other than $v$. The functions in the sum solve the same two-dimensional eigenvalue equation at the strictly positive eigenvalue $\lambda_{a,v}$. The resulting identity on a disk contradicts Lemma~\ref{brylemma}. The convex projection argument of Corollary~\ref{sep} thus gives a separating test $p_E$ on $M_a$ invariant under all the symmetries of the metric preserving $E$, in particular the projected $K$-action.

If a positive block energy stays bounded on a subsequence, there are only finitely many partial tuples in that energy range. Pass to one such tuple and use $p_E$ in this variable alone. Its lift is invariant under $K$, and the operator inequality of Corollary~\ref{sep} gives the required lower bound on every vector in this partial window. This proves necessity.
\end{proof}

The use of a real hyperbolic plane in the proof is deliberate. If a block consists solely of hyperbolic three-spaces, factorwise QUE still gives sufficiency and the classification. The proof of necessity just given uses a local two-dimensional obstruction. It makes no assertion about constant sums of squares in hyperbolic three-space.

\subsection{Congruence levels that mix the factors}\label{couple}
We describe a family to which Theorem~\ref{blockcrit} applies unconditionally. This also specifies exactly which Hecke algebra is used when a finite group ties the factors together.

For each $a$ choose a number field $k_a$ and a quaternion division algebra $D_a$ over $k_a$ split at $r_a\ge1$ real places. Write $s_a$ for the number of complex places. Put $G_a=\mathrm{SL}_1(D_a)$ and let $G_{a,f}=G_a(\mathbb A_{k_a,f})$ be its finite adelic group. The noncompact symmetric space at infinity is
\[
           S_a=(\Hyp^2)^{r_a}\times(\Hyp^3)^{s_a}.
\]
Compact archimedean factors disappear on passing to the symmetric space. The groups here are simply connected and absolutely almost simple over their respective fields. The noncompact real place supplies strong approximation away from infinity. The division hypothesis gives cocompactness. These standard facts and the correspondence between levels and congruence lattices are described in \cite{voight,morris,st}.

Consider an arbitrary open compact subgroup $U\subseteq\prod_a G_{a,f}$. It may impose relations between residues at finitely many places. Let $\Gamma(U)$ be the effective image on $\prod_a S_a$ of
\[
                \left(\prod_a G_a(k_a)\right)\cap U ,
\]
where the intersection refers to finite components. Assume that this effective lattice is torsion free. The compact space in question is
\[
                         Y_U=\Gamma(U)\backslash\prod_a S_a .
\]
At all but finitely many rational primes the level is the full product of the standard local compacts. We use the separate spherical actions there. More precisely, for each $a$ include at least the operators at the good primes splitting completely in the normal closure specified in \cite[\S2.5]{st}, omitting the finite places of exceptional level. We may simply include all spherical operators away from the finite exceptional set. Joint eigenfunctions are taken for these actions and every archimedean partial Laplacian. No operators translating between components at a bad level are needed.

\begin{lem}[A product cover at finite level]\label{core}
There are open compact subgroups $U_a^0$ of $G_{a,f}$ such that $U^0=\prod_a U_a^0$ is normal of finite index in $U$, agrees with $U$ at all good places, and yields a regular finite cover
\[
                   \prod_a M_a\longrightarrow Y_U,\qquad
 M_a=\Gamma_a(U_a^0)\backslash S_a .
\]
The deck group acts by factorwise isometries preserving every partial Laplacian. The good Hecke actions agree under pullback with the separate actions on the cover and commute with the deck group.
\end{lem}

\begin{proof}
Let $P_a$ be the projection of $U$ to $G_{a,f}$. It is compact and open. The subgroup $U$ is open of finite index in $P=\prod_a P_a$, by compactness. The intersection of its conjugates in $P$ is open and normal since there are only finitely many conjugates. In this intersection take a product neighborhood of the identity consisting of open subgroups, using the full compact factors away from the finite exceptional set. In each $P_a$ intersect the finitely many conjugates of its subgroup to make it normal. The resulting product $U^0$ lies in $U$ and has the asserted properties. Equivalently at a good place the full compact factor is already normal in $P$ and contained in $U$, so it survives all these intersections.

The associated rational product group at level $U^0$ is normal of finite index in that at $U$, by mapping the latter into the finite quotient $U/U^0$. Passing to the effective archimedean actions preserves normality and finite index. The smaller group is the product of the individual groups because the finite conditions are now independent. Its action is free since the larger effective lattice is torsion free. It follows that the covering is regular, with deck group the quotient of the effective lattices. A rational representative has one component in each $G_a(k_a)$, so the deck action is factorwise and preserves each partial Laplacian.

By strong approximation the spaces can also be written as adelic double quotients at the two levels with maximal compacts at infinity. In this description pullback is inclusion of $U$-fixed functions among $U^0$-fixed functions. At a good place the right convolution operator is literally the same on both spaces, with local Haar measure giving the local compact volume one. A deck transformation acts by the inverse finite component of a rational representative as in Section~\ref{quot}. Its good component belongs to the local compact, so it commutes with spherical convolution. At other places it commutes with this convolution because the places are different. This proves all the intertwining assertions.
\end{proof}

\begin{cor}\label{arithcrit}
For $Y_U$ as above, the criterion in Theorem~\ref{blockcrit} holds with one energy sum for each rational datum $(k_a,D_a)$, counting repeated copies separately. If $q=1$ it reduces to equidistribution. If $q\ge2$ there are nonvolume limits in every joint basis.
\end{cor}
\begin{proof}
For each single datum irreducibility follows from strong approximation. Indeed to project away a noncompact place, approximate at the remaining archimedean places while requiring finite components in the open level. The omitted place is noncompact, as required for strong approximation. Project further to obtain density for smaller subproducts. Each $M_a$ satisfies \eqref{factor} by \cite[Thm.~1 and \S\S2.4--2.5]{st} applied separately to that one field. Lemma~\ref{core} now supplies every hypothesis of Theorem~\ref{blockcrit}. For the last statement, the invariant spectral windows of the next section have unbounded dimension and a uniform positive discrepancy.
\end{proof}

A concrete comparison comes from a real quadratic field and two independent rational groups. Over the real quadratic field take a quaternion algebra ramified at two finite places and split at both real places. The resulting single datum has two hyperbolic planes and one energy sum. One bounded partial parameter is compatible with equidistribution. With two rational division algebras each split at infinity there are again two planes, but there are two energy sums. A fixed positive energy in one of them prevents convergence to volume. The universal covering metric by itself cannot distinguish the two cases.

\section{Exceptional counts with coupled levels}\label{weighted}
We work in the geometric setting of Theorem~\ref{blockcrit}. Write
\[
 n_a=\dim M_a,\qquad n=\sum_a n_a,\qquad
 n_*=\min_a n_a.
\]
For a set $J$ of block indices write
\[
 M_J=\prod_{a\in J}M_a,\qquad n_J=\sum_{a\in J}n_a.
\]
For a closed manifold $P$ of positive dimension $m$, write
\[
            \mathfrak w(P)=
 \frac{\vol(P)}{(4\pi)^{m/2}\Gamma(1+m/2)} .
\]
Here $\Gamma$ in the denominator is the gamma function. Thus the usual Weyl count below eigenvalue $T$ is asymptotic to $\mathfrak w(P)T^{m/2}$. We need a finite symmetry version which allows a nontrivial kernel on a subproduct.

\begin{lem}[Multiplicity of a fixed representation]\label{equiv}
Let $K$ be a finite group acting isometrically on a closed connected $m$-manifold $P$, $m>0$. Write $K_0$ for its kernel on $P$. Let $H$ be a fixed finite-dimensional unitary representation and $\mathcal U_P(T)$ the full Laplace window up to $T$. Then
\begin{align}
 \dim(H\otimes\mathcal U_P(T))^K
 &=
 \frac{\dim H^{K_0}}{|K/K_0|}\,
 \mathfrak w(P)T^{m/2}+o(T^{m/2}).\label{equivlaw}
\end{align}
If $H^{K_0}=0$ the left side vanishes identically.
\end{lem}

\begin{proof}
We give the heat argument for this special case of equivariant Weyl asymptotics, compare the finite isometry results of \cite{don,dggw} and the connected compact group setting of \cite{ram}. The projection to invariants is the average of the unitary action. The heat trace on the invariant subspace of $H\otimes L^2(P)$ is consequently
\begin{equation}\label{heat}
 \frac{1}{|K|}\sum_{k\in K}\chi_H(k)
                \tr(U_k e^{-t\Delta_P}),
 \qquad U_k f(x)=f(k^{-1}x),
\end{equation}
where $\chi_H$ is the character. The ordinary heat trace is asymptotic to $(4\pi t)^{-m/2}\vol(P)$. For $k\notin K_0$ the fixed set has measure zero. Indeed in normal coordinates at a fixed point it is the fixed subspace of the derivative, and an isometry with identity derivative there would be the identity on the connected manifold. The heat kernel at $(k^{-1}x,x)$ times $t^{m/2}$ tends to zero off that fixed set and is uniformly bounded for $0<t\le1$. These facts follow from the local heat expansion and the off-diagonal estimate, or from the diagonal bound by Cauchy--Schwarz and smooth off-diagonal decay. Dominated convergence gives a lower-order trace. The kernel elements in \eqref{heat} contribute the leading term with multiplier
\[
              |K|^{-1}\sum_{k\in K_0}\chi_H(k)
                       =\frac{\dim H^{K_0}}{|K/K_0|}.
\]
When this vanishes, invariance under $K_0$ alone is impossible for a nonzero tensor.

For clarity, the passage from this heat asymptotic to counting is as follows. For the multiplicity counting measure $\sigma$ on the invariant spectrum suppose $\int e^{-tx}\dd\sigma(x)\sim C t^{-\alpha}$ with $\alpha=m/2>0$ and $C>0$. Define $\sigma_T(E)=T^{-\alpha}\sigma(TE)$. Push $e^{-x}\dd\sigma_T(x)$ to $[0,1]$ by $y=e^{-x}$. Each moment of integer order $j\ge0$ tends to $C(j+1)^{-\alpha}$. These are the moments of the same pushforward of $C e^{-x}x^{\alpha-1}\dd x/\Gamma(\alpha)$. Polynomial approximation gives weak convergence of finite measures since the masses are bounded. Integrate $y^{-1}$ on $[e^{-1},1]$ and zero elsewhere. The only discontinuity has zero limiting mass. This yields $\sigma_T([0,1])\to C/\Gamma(1+\alpha)$, proving \eqref{equivlaw}.
\end{proof}

\begin{thm}[Sharp orders for arithmetic factors]\label{coupledcount}
Assume $q\ge2$. Fix a metric for weak convergence of probability measures on $Y$. For every sufficiently small fixed $\eps>0$ and every complete joint basis the number of vectors of energy at most $T$ at distance at least $\eps$ from volume is
\[
                            \asymp_\eps T^{(n-n_*)/2}.
\]
For each nonempty proper subset $I$ of the arithmetic factors there is a smooth mean-zero real observable on $Y$ for which the count of integrals above a sufficiently small fixed positive threshold has order $T^{(n-n_I)/2}$. All implied constants may be taken independent of the basis.
\end{thm}

\begin{proof}
The subsequence argument of Theorem~\ref{count} and Theorem~\ref{blockcrit} bound the exceptional set by the union of windows with at least one small positive block energy. Counting upstairs by Weyl's law gives the upper bound. We explain the lower bound for a general subset $I$.

For each $a\in I$ choose a positive simultaneous partial Laplace space $E_a$ on $M_a$ containing a vector invariant under the projection of $K$. To see that this is possible, the invariant smooth functions are infinite-dimensional. A small ball about a point with trivial effective stabilizer has disjoint translates under the effective finite group, and one may average functions supported there. Project onto simultaneous partial Laplace spaces. Their orthogonal projections commute with $K$, and only the constants have energy zero. This gives the required choices. No Hecke character needs to be fixed in this step.

Set $H=\bigotimes_{a\in I} E_a$, $P=M_{I^c}$ and let $\beta$ be the sum of the chosen energies. The space $H$ contains a nonzero $K$-fixed vector. The invariant window
\[
                (H\otimes\mathcal U_P(T-\beta))^K
\]
therefore has dimension asymptotic to a strictly positive constant times $T^{(n-n_I)/2}$ by Lemma~\ref{equiv}. It is spanned by the basis vectors in exactly that partial spectral window, since every joint basis diagonalizes the full family of partial operators.

Let $p_a$ be the separating test for $E_a$ in the proof of Theorem~\ref{blockcrit}. The product $\prod_{a\in I}p_a$ descends, is real of mean zero and has compression at least $\prod_{a\in I}\delta_{E_a}$ on this window. This yields the lower bound for the observable. Its upper bound follows from \eqref{norm} in each selected factor and from zero mean at block energy zero. Finally take $I$ to be a single factor of dimension $n_*$ and use compactness of the measures separated from volume by its test to obtain the lower bound in the weak metric.
\end{proof}

The full count on $Y$ has order $T^{n/2}$. The proportion of exceptional vectors at small fixed discrepancy therefore has order $T^{-n_*/2}$. The exponent depends on the smallest arithmetic factor. For example, a pair of irreducible four-dimensional blocks has $n=8$ and $n_*=4$, giving order $T^2$ exceptions in a spectrum of order $T^4$. Four independent arithmetic surfaces have the same dimension and the same universal cover when the four-dimensional blocks each come from two real places. Their exceptional count is instead of order $T^3$.

\section{What an exceptional spectral window remembers}\label{averages}
A single eigenfunction in an invariant space can have several possible reduced states. Averaging over a complete spectral window removes this choice. We identify the resulting density, and then use it to extend Theorem~\ref{manythm} to the coupled quotients. In this section the assumption of a two-dimensional direction in each block can be dropped. The argument uses partial Laplacians on products of real hyperbolic spaces of dimensions two and three.

\subsection{The limiting reduced state}
Split the blocks into two nonempty sets $I$ and $J$. Let $H$ be a nonzero finite-dimensional $K$-stable simultaneous partial Laplace space on $M_I$. Denote by $N$ the kernel of $K$ acting on $P=M_J$ and put $H_0=H^N$. Assume $H_0\ne0$. Let
\[
    \mathcal V_T=\big(H\otimes \mathbf 1_{(T,2T]}(L_J)L^2(P)\big)^K,
                  \qquad L_J=\sum_{a\in J}L_a .
\]
The spectral projection in this formula uses the sum on $P$. Equip $\mathcal V_T$ with the maximally mixed state, namely its orthogonal projector divided by its dimension. This operation is just averaging over any orthonormal basis of the window. For a subspace $E$ of functions we retain the notation $p_E=\sum |e|^2$ for its projector diagonal.

\begin{prop}\label{average}
The reduced state on $H$ of this normalized projector tends in trace norm to the orthogonal projector onto $H_0$ divided by $\dim H_0$. In particular the averaged first marginal tends to
\[
                           \frac{p_{H_0}}{\dim H_0}\,m_I .
\]
If \eqref{factor} holds for the moving blocks and the window is averaged in a joint eigenbasis as above, the full averaged measures upstairs tend to this marginal times $m_J$.
\end{prop}

\begin{proof}
Decompose $H$ into irreducibles as in Proposition~\ref{blocks}, and write $d_\tau=\dim U_\tau$. Let $b_\tau(T)$ be the multiplicity of $U_\tau^*$ in the moving window. The invariants in the corresponding pair have one identity line times the two multiplicity spaces. Taking the partial trace of the \emph{unnormalized} projector onto $\mathcal V_T$ yields on $U_\tau\otimes M_\tau$ the operator
\[
                      \frac{b_\tau(T)}{d_\tau} I_{U_\tau\otimes M_\tau}.
\]
Indeed tracing a unit identity tensor gives $I_{U_\tau}/d_\tau$ and summation over the high multiplicity space repeats this $b_\tau(T)$ times.

Since $N$ is normal, $U_\tau^N$ is either zero or all of $U_\tau$. The multiplicity $b_\tau(T)$ is the dimension of the invariants after tensoring the moving window with $U_\tau$. Subtracting \eqref{equivlaw} at $T$ from its value at $2T$ gives
\[
 \frac{b_\tau(T)}{d_\tau}=
 \begin{cases}
 \displaystyle
 \frac{(2^{n_J/2}-1)\mathfrak w(P)}{|K/N|}\,T^{n_J/2}
                +o(T^{n_J/2}) &\text{if } U_\tau^N=U_\tau,\\[5pt]
 0 &\text{otherwise}.
 \end{cases}
\]
Only finitely many types occur in $H$. Dividing by the total trace now gives the claimed trace-norm limit and the marginal formula.

For the last assertion, fix $R$. The dimension of the part of the window in which any particular moving block has energy at most $R$ is $O_R(T^{(n_J-n_a)/2})$, by counting upstairs. Its proportion tends to zero. On the rest of the window, \eqref{blbound} replaces the moving variables by volume, uniformly in the joint vectors, with error at most
$\sum_{a\in J}\sup_{\lambda(E)>R}q_a(E)$. First let $T$ and then $R$ tend to infinity. The marginal convergence already proved gives the full formula.
\end{proof}

In the case of the diagonal involution in Theorem~\ref{diag}, the action on the moving surface is faithful, so $H_0=H$. In contrast, if a subgroup acts on the fixed side alone, all nontrivial types for that subgroup disappear before any limit is taken. This is why substituting the full projector diagonal of $H$ in the general formula would give an incorrect answer.

\subsection{A relative pre-trace argument}
Take $I=\{a\}$ and $J$ its nonempty complement. Let $N_a$ be the image on $M_a$ of the kernel $N$ just used. The action of $N_a$ is free. Indeed a nonidentity element fixing a point would lift to an element of $K$ fixing that point and every point of $P$, contrary to freeness on the product. This argument uses the kernel on $P$. The full projection of $K$ to $M_a$ can have fixed points, as in Theorem~\ref{diag}. We need independence of the diagonals $p_{E^{N_a}}$ as $E$ varies over full simultaneous partial Laplace spaces of $M_a$.

\begin{lem}\label{generaldiag}
Suppose the projected finite isometries lift to isometries preserving the individual hyperbolic factors of the universal cover, as in Lemma~\ref{core}. Then these invariant diagonals have infinite-dimensional span modulo constants.
\end{lem}
\begin{proof}
Write $\widetilde M_a=\prod_v \Hyp^{d_v}$ and let $\Gamma'$ be the group of lifts of $N_a$ to $\widetilde M_a$. This is a discrete finite extension of the lattice. Work in a small relatively compact open ball of regular points on the cover. Such a ball exists by proper discontinuity and the empty interior of the fixed sets of nonidentity isometries. There the function
\[
        r(x)=\min_{\gamma\in\Gamma'\setminus\{1\}} d(x,\gamma x)
\]
is strictly positive and locally a minimum over a finite set. It is nonconstant on every open subball. Indeed the squared displacement of each isometry is real analytic in this product and cannot be constant on an open set. To see the latter point, choose a component in which the isometry is nonidentity. In real hyperbolic space such an isometry moves some point at infinity. On a ray to that point the distance to the image ray at equal parameter tends to infinity, as follows from the hyperbolic distance formula. Keeping the other components fixed proves unboundedness. Analytic continuation and the finite-union argument of Lemma~\ref{diagspan} finish the claim.

Choose $x_1,\ldots,x_b$ in a ball with strictly increasing values of $r$. For each $j$ select an element realizing the minimum at $x_j$ and write $s_{j,v}$ for its component displacements. Thus $\sum_v s_{j,v}^2=r(x_j)^2$. Choose smooth nonnegative profiles $k_{j,v}$ of the \emph{squared} distance, positive at $s_{j,v}^2$, with compact supports so small that on the support of their product
\[
             0<\sum_v u_v<r(x_{j+1})^2,\qquad u_v\ge0
\]
when $j<b$, keeping only the lower restriction for $j=b$. Using squared distances ensures smoothness if an individual component displacement is zero. Periodize the kernel
\[
          \prod_v k_{j,v}\big(d(x_v,y_v)^2\big)
\]
in its second variable over $\Gamma'$. As in Lemma~\ref{diagspan}, its diagonal values at the selected points form a triangular matrix with positive diagonal.

To identify the spectral expansion on the cover, first periodize by $\Gamma_a$ on the smooth cover $M_a$, then sum over $N_a$ in the second variable. The first operation gives a scalar on each partial Laplace space $E$. In fact unfolding and taking the radial averages one variable at a time uses the equations
\[
         u''+(d_v-1)\coth(r)u'+\lambda_v u=0
\]
with regular initial data. Uniqueness follows by integrating with weight $\sinh(r)^{d_v-1}$. The second operation multiplies the resulting scalar operator by $|N_a|$ times the orthogonal projector onto $E^{N_a}$. Smoothness gives uniform convergence on the diagonal exactly as before. If the invariant diagonals spanned a finite-dimensional space, the arbitrarily large triangular matrices would have bounded rank. This is impossible.
\end{proof}

\begin{cor}\label{infblock}
If $q\ge2$, every joint basis on the compact quotients $Y_U$ has infinitely many linearly independent spatial limits. The conclusion holds for any orthonormal basis diagonalizing just the archimedean partial Laplacians. It also holds with purely complex noncompact places in some or all of the data, provided each datum has at least one noncompact place and the same product cover description.
\end{cor}
\begin{proof}
Choose any one fixed block. Proposition~\ref{average} puts every normalized nonzero invariant diagonal measure in the closed convex hull of first marginals of lifts of limits, by the separation argument of Theorem~\ref{manythm}. Changing the finite quotient does not change continuity of the lifting operation on measures. Lemma~\ref{generaldiag} contradicts finite-dimensionality of that hull's linear span. Only the first marginal part of Proposition~\ref{average} was used.
\end{proof}

\subsection{Consequences for the formulation}
The examples and criteria separate three claims. The unrestricted volume assertion with total energy divergence fails even on a smooth compact quotient without a global product decomposition. On the compact quaternionic quotients of Corollary~\ref{arithcrit}, all the spatial exceptions are accounted for by bounded positive energy on an arithmetic factor. A single irreducible datum has no such factor along a high-energy sequence. The argument gives no counterexample to arithmetic QUE in the irreducible setting.

The absence of a global product decomposition would therefore be insufficient as a replacement hypothesis. The condition in Theorem~\ref{blockcrit} survives finite coupling of the levels, allows zero-energy variables, and permits unbalanced growth within an irreducible datum. The need for an arithmetic decomposition, even with the local metric held fixed, is precisely what the two examples of four-dimensional quotients illustrate.

\end{document}